\documentclass[11pt]{article}

\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\inner}[2]{\langle #1,\,#2\rangle}
\newcommand{\Cone}{\operatorname{Cone}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\SymBil}{\operatorname{SymBil}}
\newcommand{\vect}{\operatorname{vec}}
\newcommand{\Acl}{A_{\mathrm{cl}}}
\newcommand{\Dcl}{D_{\mathrm{cl}}}
\newcommand{\ccl}{c_{\mathrm{cl}}}
\newcommand{\Pcl}{P_{\mathrm{cl}}^{\sharp}}
\newcommand{\Scl}{S_{\mathrm{cl}}}
\newcommand{\Ac}{\mathcal{A}}
\newcommand{\Nc}{\mathcal{N}}
\renewcommand{\theta}{\vartheta}

\title{Non-flat toroidal compactifications of the universal abelian variety in genus five and above}

\date{\today}

\begin{document}
\maketitle

{\small
\begin{center}
  {\bfseries Attribution\vspace{-.5em}}
\end{center}
\begin{quotation}
The computations were carried out, and both counterexamples were produced, by AI models (Claude Opus~4.8 and GPT-5.5 for the initial code, GPT-5.6-Sol for the search and certificates, later Claude models for the exposition and citations). This work was directed by David Holmes, who also posed the original problem, and assisted the models in understanding the mathematics at various points. 
\end{quotation}
}

\begin{abstract}
We prove that two mixed Delaunay--Voronoi models of the universal abelian
variety are not flat in genus five: the classical model over the
second-Voronoi compactification and the model over the finite cover that
records a symmetric theta divisor. Both counterexamples arise from the same
monoid-theoretic obstruction: two inequivalent minimal elements in one
fibre-degree slice acquire a common positive translate. The ordinary Delaunay
cells and cones are certified by exact all-lattice-point computations; after
this geometric input, the obstruction is verified by the integer calculations
displayed below. Combining the genus-five example in the fixed-theta model
with a theorem of Nakamura--Sugawara gives the sharp threshold: the morphism
is flat exactly in genera at most four.
\end{abstract}

\section{Introduction}
\label{sec:introduction}

Let $\Ac_g$ denote the moduli stack over $\Z$ of principally polarized
abelian varieties of dimension $g$, and let
$\Ac_{g,1}\to\Ac_g$ denote the universal abelian variety. We study two
toroidal models of this universal abelian variety. The first is the classical
mixed Delaunay--Voronoi model over the second-Voronoi compactification of
$\Ac_g$. The fan used there is the one produced by Voronoi's second reduction
theory \cite{Voronoi1908,Voronoi1909}; the toroidal compactification it defines,
and the model of the universal abelian variety over it, go back to Mumford's
analytic construction \cite{Mumford} and to Namikawa
\cite{Namikawa1,Namikawa2,NamikawaLNM}, Ash--Mumford--Rapoport--Tai \cite{AMRT}
and Faltings--Chai \cite[Chapter~VI, Section~1]{FaltingsChai}; see Alexeev--Nakamura
\cite{AlexeevNakamura} and Alexeev \cite{Alexeev} for the moduli-theoretic form
of the family, and \cite{EdGFS} for a recent survey of the combinatorics. The
second lies over $\Nc_g$, the stack parametrizing a principally
polarized abelian variety together with a symmetric theta divisor. The
morphism $\Nc_g\to\Ac_g$ is a torsor under the finite group scheme
$\Ac_{g,1}[2]$; this is the theta level structure of Faltings--Chai
\cite[Chapter~IV, Section~7, p.~132]{FaltingsChai}, and we use it in the
form of \cite[Section~1.1]{BBHdJ}. We call the latter model the
\emph{fixed-theta model}.

Both toroidal morphisms are defined over $\operatorname{Spec}\Z$, and all
flatness assertions below concern these integral morphisms. In particular,
the positive fixed-theta result includes residue characteristic two.

Our conclusions are the following.

\begin{theorem}[Main results]
\label{thm:main}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The classical mixed Delaunay--Voronoi morphism is not flat in genus
  five. The same rank-five chart occurs on the boundary in every genus
  $g\geq 5$, so the classical morphism is non-flat in all such genera.
\item The fixed-theta mixed Delaunay--Voronoi morphism is non-flat in every
  genus $g\geq 5$ and flat in every genus $g\leq 4$.
\end{enumerate}
\end{theorem}

\paragraph{Context.}
Flatness of these morphisms in genus at least five has been an open
question. Alexeev, discussing the normalized Namikawa family, writes that
``the flatness of the second is somewhat unclear''
\cite[Section~2.15, p.~661]{Alexeev}; the survey \cite[Proposition~6.12,
p.~74]{EdGFS} describes the second-Voronoi family as proper and
equidimensional, not as flat; and \cite[Section~1.4]{BBHdJ} records that the
fixed-theta morphism ``is not known to be flat for $g\geq5$''. The failures
for $g\geq5$ already in the literature concern integrality of tilings, whose
stated consequence is non-reduced fibres, not non-flatness
\cite[Proposition~6.10]{EdGFS}.

\paragraph{What is new.}
Both genus-five examples come from our own computer search. The classical
form $\Acl$ of Section~\ref{sec:classical} is, up to a factor of four, a Gram
matrix of the classical lattice $D_5^*$; the fixed-theta form $B_\theta$ of
Section~\ref{sec:theta} is, as far as we know, new. The non-flat slices, the
minimality certificates and the parity obstruction built on them are new.
The geometric phenomenon behind the fixed-theta
example is not new: Delaunay simplices of determinant two exist in dimension
five \cite[p.~796]{ErdahlRyshkov}; see Section~\ref{sec:theta-form} for
exactly what is known. The low-genus flatness assertion combines our slice
lemma with a theorem of Nakamura--Sugawara \cite{NakamuraSugawara}.

The proof of the fixed-theta flatness assertion for $g\leq4$ is independent
of the geometric certificate. The argument does not settle the classical
problem in genera at most four.

\paragraph{The mechanism.}
The coordinate algebra of a mixed toric chart decomposes according to fibre
degree. Flatness of the whole algebra over the base would force every
degree summand to be flat. In each genus-five example, we isolate
one such summand and find two elements with the following properties:

\begin{itemize}
\item neither element can be reduced by a nonunit of the base monoid;
\item the two elements are inequivalent modulo the units of the base; and
\item suitable positive translates of the two elements coincide.
\end{itemize}

The last equality gives a relation between two elements that would have to
belong to an independent local basis if the summand were flat.
Lemma~\ref{lem:overlap} packages this obstruction.

The two examples establish minimality differently. In the classical chart,
five active inequalities at each candidate form a unimodular matrix. In the
fixed-theta chart, a parity relation among four rays forces the only possible
slack to vanish.

\paragraph{Route through the proof.}
Section~\ref{sec:setup} derives a formula for a fibre-degree slice from an
ordinary Delaunay cell and proves the algebraic obstruction.
Section~\ref{sec:certificate} explains the exact finite certificate required
to identify the two ordinary Delaunay cones. Sections~\ref{sec:classical}
and \ref{sec:theta} apply the obstruction to the classical and fixed-theta
charts, respectively.
Section~\ref{sec:genera} propagates the examples to higher genus and treats
the low-genus fixed-theta case.

\paragraph{Trust boundary.}
The proof has three kinds of input.

\begin{itemize}
\item We use the standard toroidal and toric descriptions of the mixed
  Delaunay--Voronoi charts. These go back to
  \cite{Mumford,Namikawa1,Namikawa2,NamikawaLNM,AMRT,FaltingsChai,%
AlexeevNakamura}; we follow the integral structures of Faltings--Chai
  \cite[Notation~IV.2.1, Chapter~IV, Section~7, and Chapter~VI,
  Section~1]{FaltingsChai}, in the form used in
  \cite[Sections~4.3 and~6.2]{BBHdJ}.
\item Exact finite computations certify the two ordinary Delaunay cones and
  their cell decompositions. Section~\ref{sec:certificate} states exactly
  what is checked.
\item For genera at most four, we use the theorem of
  Nakamura--Sugawara \cite[Theorem~1.3]{NakamuraSugawara} that the relevant
  Delaunay decompositions are simplicially generating. They attribute the
  statement itself to Voronoi \cite{Voronoi1909}, recording that it is only
  implicit there; compare \cite[1.14]{AlexeevNakamura}.
\end{itemize}

Once the two ordinary cone presentations have been certified, the
non-flatness arguments consist entirely of the displayed integer
calculations. They may be checked by hand or by the pure-Python scripts
listed in Section~\ref{sec:repro}. A separate Sage script verifies directly,
over all lattice points, that the displayed ordinary cones are the required
Delaunay cones. No floating-point computation and no stabilization of a
bounded search is used as a proof.

The certificate data and all three checking scripts accompany this note as
ancillary files. They are named, with the commands that run them, in
Section~\ref{sec:repro}.

\section{Monoid slices and the flatness obstruction}
\label{sec:setup}

This section separates the common argument from the two genus-five
certificates. We first fix notation, then recover one fibre-degree slice from
an ordinary Delaunay cell, and finally prove the algebraic obstruction used
in both examples.

\subsection{Notation}
\label{sec:notation}

All monoids are written additively. For a lattice $L$ and a commutative ring
$A$, write
\[
  L_A=L\otimes_{\Z}A.
\]
Throughout the non-flatness arguments, $k$ denotes an arbitrary field. The
underlying toric charts are defined over $\Z$: failure after base change to
$k$ detects non-flatness of the integral morphism, whereas the low-genus
positive result will be proved directly for $\Z$-monoid algebras.

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}p{0.25\textwidth}p{0.68\textwidth}@{}}
\multicolumn{2}{@{}l}{\textit{General notation}}\\[2pt]
$W$ & The rank-$g$ fibre lattice.\\
$N$, $M=\Hom(N,\Z)$ & The lattice of quadratic data on the base and its dual.\\
$\sigma$ & A closed ordinary Delaunay cone in $N_\R$.\\
$\sigma^\vee$, $\sigma^\perp$
  & The dual cone in $M_\R$ and the annihilator of $\sigma$.\\
$a$, $\ell$
  & A quadratic potential in $\sigma$ and a real linear form on $W$.\\
$P=\sigma^\vee\cap M$
  & The base monoid.\\
$U=P^\times=\sigma^\perp\cap M$
  & The group of units of $P$.\\
$\widetilde{\sigma}_0$, $Q$
  & The mixed cone at the cell $\{0\}$ and its integral dual monoid.\\
$\deg$, $Q_c$
  & The fibre-degree map $Q\to W$ and its degree-$c$ slice.\\
$\epsilon_x$
  & Evaluation at $x\in W$, viewed as an element of $M_\Q$.\\
$u_D$
  & The linear Delaunay interpolant attached to a cell $D$.\\
$\Cone(D)$
  & The nonnegative real span of a cell $D$ containing $0$.\\
$k[-]$
  & A monoid algebra, or the corresponding monomial module for a
    monoid-set.\\[4pt]
\multicolumn{2}{@{}l}{\textit{Classical example}}\\[2pt]
$\Acl$, $\Dcl$, $\ccl$
  & The form, selected Delaunay cell, and selected fibre degree.\\
$C_{\mathrm{cl}}$, $C_i$
  & The $10\times5$ inequality matrix and its rows.\\
$\pi$, $j$
  & A quotient map from the dual base lattice and a chosen right inverse.\\
$H_i$
  & The ten primitive ray forms.\\
$b_{\mathrm{cl}}$
  & The vector of integral lower bounds for the selected slice.\\
$\Pcl$, $\Scl$
  & The sharpened classical base monoid and its selected slice.\\[4pt]
\multicolumn{2}{@{}l}{\textit{Fixed-theta example}}\\[2pt]
$\rho$, $L_0$, $K_0$
  & The theta characteristic, the $\rho=0$ base lattice, and an intrinsic
    basis.\\
$B_\theta$, $D_\theta$, $c_\theta$
  & The form, selected simplex, and selected fibre degree.\\
$r_i$, $R_\theta$
  & The eight primitive rays and the matrix having them as rows.\\
$b_\theta$
  & The vector of integral lower bounds for the selected slice.\\
$P_\theta$, $S_\theta$
  & The fixed-theta base monoid and its selected slice.\\
\end{tabular}
\end{center}

\subsection{The mixed cone and its grading}
\label{sec:mixed-cone}

Let $W$ be a free abelian group of rank $g$. In the classical model, the base
lattice is
\[
  N_{\mathrm{cl}}=\SymBil(W,\Z),
\]
the lattice of integral symmetric bilinear forms on $W$; this is the lattice
$B(X)$ of \cite[Notation~IV.2.1, p.~96]{FaltingsChai}. On the fixed-theta
chart with theta characteristic $\rho=0$, it is the lattice
$N_\theta=Q_0(W)$ of integer-valued quadratic functions $a$ on $W$ with
$a(-w)=a(w)$ and $a(0)=0$, which is the lattice $Q_0(X)$ of
\cite[Chapter~IV, Section~7, p.~132]{FaltingsChai}, described concretely as
the even-diagonal lattice $L_0$ in Section~\ref{sec:theta-lattice}. In either
of the two genus-five charts, write $N$ for the relevant base lattice and
put
\[
  M=\Hom(N,\Z).
\]

For $a\in N_\R$, let $B_a$ be its associated symmetric bilinear form. On the
classical chart and the fixed-theta chart with $\rho=0$, the corresponding
quadratic potential is
\begin{equation}
\label{eq:quadratic-potential}
  a(x)=\frac12 B_a(x,x).
\end{equation}
Thus, if $A$ is the symmetric matrix of $B_a$, then
$a(x)=\frac12x^tAx$.

The factor $\frac12$ in \eqref{eq:quadratic-potential} is the integral
structure of Faltings--Chai. In their compactification of the universal
abelian variety, a point $(b,l)$ of the lattice $B(X)\times X^*$ is read as
the quadratic function $\mu\mapsto b(\mu,\mu)+2\,l(\mu)$
\cite[Chapter~VI, Section~1, p.~195]{FaltingsChai}; dividing by two changes
neither the lattice nor any of the inequalities below, and
\cite[Section~4.3]{BBHdJ} writes the potential in the divided form
\eqref{eq:quadratic-potential} that we use. It is not a harmless choice of
scale. The classical literature on Delaunay decompositions
\cite{Delone,Voronoi1908,Voronoi1909,ErdahlRyshkov,Schuermann} works with
$B_a$ itself. Rescaling $B_a$ by a positive constant changes no Delaunay cell
and no Delaunay cone, so those sources may be, and below are, cited for the
ordinary Delaunay geometry; but it does move the evaluation characters
$\epsilon_x$ of Section~\ref{sec:slice} inside $M_\Q$, and hence changes the
slices $Q_c$. Citations below are therefore split accordingly.

Let $\sigma\subset N_\R$ be a closed ordinary Delaunay cone. Its dual cone and
annihilator are
\[
  \sigma^\vee
  =
  \{m\in M_\R:\inner{m}{r}\geq0
    \text{ for every }r\in\sigma\}
\]
and
\[
  \sigma^\perp
  =
  \{m\in M_\R:\inner{m}{r}=0
    \text{ for every }r\in\sigma\}.
\]
It is enough to test these conditions on the rays of $\sigma$. The integral
dual monoid is
\[
  P=\sigma^\vee\cap M.
\]
Its unit group is
\[
  P^\times=\sigma^\perp\cap M,
\]
because both $p$ and $-p$ lie in $\sigma^\vee$ exactly when $p$ annihilates
$\sigma$. We abbreviate this group by $U$. A monoid is \emph{sharp} if its
only unit is $0$.

For an ordinary Delaunay cell $D$ with vertex set
$\operatorname{Vert}(D)$, the mixed cone is
\begin{equation}
\label{eq:general-mixed-cone}
  \widetilde{\sigma}_D
  =
  \left\{
    (a,\ell)\in
    \sigma\times\Hom(W,\R):
    a(x)+\ell(x)\geq a(v)+\ell(v)
    \begin{array}{l}
      \text{for every }x\in W\\[-2pt]
      \text{and }v\in\operatorname{Vert}(D)
    \end{array}
  \right\}.
\end{equation}
For the zero-dimensional cell $\{0\}$, this specializes to
\begin{equation}
\label{eq:zero-mixed-cone}
  \widetilde{\sigma}_0
  =
  \left\{
    (a,\ell)\in\sigma\times\Hom(W,\R):
    a(x)+\ell(x)\geq0
    \text{ for every }x\in W
  \right\}.
\end{equation}

The cone \eqref{eq:general-mixed-cone} over a Delaunay cell is the one
appearing in Mumford's construction \cite{Mumford}, in
\cite{Namikawa1,Namikawa2,NamikawaLNM,AlexeevNakamura}, and in
\cite[Remark~VI.1.6(b), p.~197]{FaltingsChai}, where the mixed
decomposition is cut out by the polarization function
$(a_1,\dots,a_s)\mapsto-\sum_j\min_{\mu}a_j(\mu)$ and called a mild
generalization of the Voronoi--Delaunay decomposition; the passage from a
rational polyhedral cone to the affine toric chart
$\operatorname{Spec}k[\sigma^\vee\cap M]$ is the standard one of
\cite{KKMS,CLS}. In the integral structure of
\cite[Chapter~VI, Section~1]{FaltingsChai} and
\cite[Sections~4.3.3, 4.3.4, and~6.2]{BBHdJ}, projection onto the first
factor induces an injection of dual monoids
\begin{equation}
\label{eq:base-to-mixed}
  P=\sigma^\vee\cap M
  \longrightarrow
  Q=\widetilde{\sigma}_0^\vee\cap(M\oplus W).
\end{equation}

The second coordinate defines the fibre-degree map
\[
  \deg\colon Q\longrightarrow W.
\]
For $c\in W$, set
\[
  Q_c=\{m\in M:(m,c)\in Q\}.
\]
For any commutative monoid $T$, the notation $k[T]$ means the $k$-vector
space with basis $\{X^t:t\in T\}$ and multiplication
$X^tX^{t'}=X^{t+t'}$. Likewise, $k[Q_c]$ denotes the $k[P]$-module with
basis $\{X^m:m\in Q_c\}$. Since the action of $P$ preserves fibre degree,
\begin{equation}
\label{eq:degree-decomposition}
  k[Q]=\bigoplus_{c\in W}k[Q_c]
\end{equation}
as $k[P]$-modules. The same decomposition holds over $\Z$.

\subsection{Recovering a fibre-degree slice}
\label{sec:slice}

The next formula is the bridge from ordinary Delaunay geometry to the mixed
chart. It recovers the required slice $Q_c$ without enumerating the full
mixed cone.

Let $D$ be a full-dimensional Delaunay cell that contains $0$. Define
\[
  \Cone(D)=
  \left\{
    \sum_{v\in D}\lambda_vv:
    \lambda_v\in\R_{\geq0}
  \right\}.
\]
This is the real cone spanned by $D$, not the semigroup generated by the
vertices of $D$. The distinction will be essential in
\eqref{eq:theta-missing-degree}.

For every $x\in W$, define the evaluation character
\[
  \epsilon_x\in M_\Q,
  \qquad
  \epsilon_x(a)=a(x).
\]
The co-sphericity relations for $D$ identify the classes of the vertex
evaluations with the values of a unique linear map
\[
  u_D\colon W_\R\longrightarrow M_\R/\sigma^\perp,
  \qquad
  u_D(v)=\epsilon_v\bmod\sigma^\perp
\]
for each vertex $v$ of $D$.

For $c\in\Cone(D)\cap W$, polyhedral duality gives
\begin{equation}
\label{eq:slice-formula}
  Q_c=
  \bigl(u_D(c)+\sigma^\vee\bigr)\cap M.
\end{equation}
Only the class of $u_D(c)$ modulo $\sigma^\perp$ matters in this formula.

We include the derivation because it explains exactly which part of the
ordinary geometry controls the mixed slice. The real dual of
\eqref{eq:zero-mixed-cone} is
\begin{equation}
\label{eq:farkas-dual}
  \bigl(\sigma^\vee\times\{0\}\bigr)
  +
  \Cone\{(\epsilon_x,x):x\in W\}.
\end{equation}
Although \eqref{eq:zero-mixed-cone} is written using all lattice points, it is
rational polyhedral; a finite subcollection of its half-spaces suffices, and
\eqref{eq:farkas-dual} is the corresponding finite
Farkas-duality statement \cite{Farkas}; see also \cite[Chapter~1]{CLS}.

For every $a\in\sigma$, the empty-sphere inequality of Delaunay \cite{Delone}
for $D$ says
\begin{equation}
\label{eq:empty-sphere}
  \epsilon_x(a)-u_D(x)(a)\geq0
  \qquad\text{for every }x\in W.
\end{equation}
Equivalently, if $a$ is represented by a matrix $H$ and $h_D$ is the affine
interpolant of $q_H(x)=\frac12x^tHx$ through the vertices of $D$, then
\eqref{eq:empty-sphere} is the inequality
$q_H(x)\geq h_D(x)$ used in Section~\ref{sec:cells}. Consequently,
$\epsilon_x-u_D(x)$ belongs to $\sigma^\vee$.

Suppose that $(m,c)$ is represented by the right-hand side of
\eqref{eq:farkas-dual}. Linearity of $u_D$ and
\eqref{eq:empty-sphere} then imply
\[
  m-u_D(c)\in\sigma^\vee.
\]
This proves one inclusion in \eqref{eq:slice-formula}.

Conversely, write
\[
  c=\sum_{v\in\operatorname{Vert}(D)}\lambda_vv,
  \qquad
  \lambda_v\geq0.
\]
Choose a lift $\widetilde u_D(c)\in M_\R$ of the class $u_D(c)$, and put
\[
  \delta
  =
  \sum_{v\in\operatorname{Vert}(D)}
  \lambda_v\epsilon_v-\widetilde u_D(c).
\]
The interpolation property gives $\delta\in\sigma^\perp$, so
$-\delta\in\sigma^\vee$. Hence
\[
  \bigl(\widetilde u_D(c),c\bigr)
  =
  \sum_{v\in\operatorname{Vert}(D)}
  \lambda_v(\epsilon_v,v)+(-\delta,0)
\]
belongs to \eqref{eq:farkas-dual}. Adding
$\sigma^\vee\times\{0\}$ proves the reverse inclusion.

Let $r_1,\dots,r_s$ be the primitive extreme rays of $\sigma$, where a lattice
vector is \emph{primitive} if the greatest common divisor of its coordinates
is one. Pairing \eqref{eq:slice-formula} with these rays gives
\begin{equation}
\label{eq:slice-inequalities}
  Q_c=
  \left\{
    m\in M:
    \inner{m}{r_i}\geq
    \left\lceil\inner{u_D(c)}{r_i}\right\rceil
    \text{ for }1\leq i\leq s
  \right\}.
\end{equation}
The pairing with $u_D(c)$ is well-defined because every $r_i$ annihilates
$\sigma^\perp$.

The ceilings in \eqref{eq:slice-inequalities} give valid lower bounds, but an
individual bound need not be attained by a lattice point. In the fixed-theta
example, two explicit points together attain every displayed bound; the
classical argument does not require such an attainment statement.

\subsection{Overlapping minimal elements}
\label{sec:overlap}

We now isolate the algebraic obstruction. A minimal element of a slice would
have to begin a generator in a flat local module. Two inequivalent minimal
elements would therefore begin independent generators. If positive
translates of those elements coincide, the meeting point supplies an
impossible relation.

A commutative monoid is \emph{fine} if it is finitely generated and integral.
It is \emph{saturated} if, whenever $x$ belongs to its groupification and
$nx$ belongs to the monoid for some integer $n>0$, the element $x$ already
belongs to the monoid. It is \emph{torsion-free} if its groupification is
torsion-free. These are the standard monoid-theoretic notions; see
\cite[(1.1)]{KatoToric} and \cite[Section~I.1.3]{Ogus}.
Flatness of a monomial module over a monoid algebra is governed by a general
criterion, which we record because Lemma~\ref{lem:overlap} is a special case of
it. For a homomorphism $h\colon P\to Q$ of integral monoids, Kato proved that
$k[Q]$ is flat over $k[P]$ for every field $k$ if and only if $h$ is injective
and satisfies the condition I1 below, and that I1 is equivalent to $h$ being
\emph{integral}, that is, to every push-out of $h$ along a homomorphism of
integral monoids being integral \cite[Proposition~4.1(1)]{KatoFI}. For an integral monoid $P$ acting on a set $S$, the module $k[S]$ is flat
over $k[P]$ for every field $k$ exactly when $S$ is a filtered direct limit of
free $P$-sets, equivalently when $S$ satisfies the two conditions I1 and I2 of
\cite[Proposition~I.4.5.6]{Ogus}; see \cite[Theorem~I.4.5.7 and
Proposition~I.4.5.12]{Ogus}, which extends Kato's criterion from
homomorphisms to monoid actions; integrality is
\cite[Definition~I.4.6.2]{Ogus}. The
hypotheses of Lemma~\ref{lem:overlap} violate condition I1, and we give the
short direct argument rather than invoking the general statement.

For a $P$-set $S$, let $k[S]$ be the $k[P]$-module with basis
$\{X^s:s\in S\}$ and action
\[
  X^pX^s=X^{p+s}.
\]

\begin{lemma}[Overlapping minimal elements]
\label{lem:overlap}
Let $P$ be a fine, saturated, torsion-free monoid, and let $U=P^\times$.
Let $S$ be a $P$-stable subset of a lattice that is finitely generated as a
$P$-set. An element $x\in S$ is \emph{minimal modulo units} if
\[
  x-p\in S,\quad p\in P
  \qquad\Longrightarrow\qquad
  p\in U.
\]
Suppose that $x,y\in S$ are minimal modulo units, are not translates of one
another by $U$, and satisfy
\begin{equation}
\label{eq:overlap-relation}
  x+p=y+q
\end{equation}
for some nonunits $p,q\in P$. Then $k[S]$ is not flat over $k[P]$ for any
field $k$. Consequently, a toric map with $k[S]$ as one of its
fibre-degree summands is not flat.
\end{lemma}

\begin{proof}
Put
\[
  A=k[U],
  \qquad
  K=\Frac(A),
\]
and base-change from $A$ to $K$:
\[
  R_K=K\otimes_Ak[P],
  \qquad
  F_K=K\otimes_Ak[S].
\]
Let $\mathfrak m\subset R_K$ be the ideal generated by the monomials
associated with nonunits of $P$. Then $\mathfrak m$ is maximal and
\[
  R_K/\mathfrak m=K.
\]

Minimality modulo units implies that the classes of $X^x$ and $X^y$ survive
in $F_K/\mathfrak mF_K$. Because $x$ and $y$ are not unit translates, these
two classes are linearly independent over $K$.

Suppose, for contradiction, that $(F_K)_{\mathfrak m}$ is flat over
$(R_K)_{\mathfrak m}$. The module is finite because $S$ is finitely
generated as a $P$-set. Since $(R_K)_{\mathfrak m}$ is a noetherian local
ring, the finite flat module $(F_K)_{\mathfrak m}$ is free
\cite[Tag~00NZ]{Stacks}. Extend the
residue classes of $X^x$ and $X^y$ to a $K$-basis of
\[
  (F_K)_{\mathfrak m}/\mathfrak m(F_K)_{\mathfrak m},
\]
using $X^x$ and $X^y$ themselves as the first two lifts. Choose arbitrary
lifts of the remaining basis elements. Nakayama's lemma makes these lifts an
$(R_K)_{\mathfrak m}$-basis.

Equation~\eqref{eq:overlap-relation} gives the relation
\[
  X^pX^x-X^qX^y=0.
\]
Both coefficients are nonzero in the domain $(R_K)_{\mathfrak m}$, which
contradicts the linear independence of a basis. Therefore
$(F_K)_{\mathfrak m}$ is not flat.

Flatness is preserved by base change and localization, so $k[S]$ was not
flat over $k[P]$. Finally, \eqref{eq:degree-decomposition} makes $k[S]$ a
direct summand of the full mixed monoid algebra in the applications below.
Flatness of that algebra would therefore imply flatness of $k[S]$.
\end{proof}

If $P$ is sharp, then $P^\times=\{0\}$, so minimality modulo units is ordinary
minimality.

\section{The geometric certificate}
\label{sec:certificate}

Both counterexamples require the same geometric input: a complete list of
Delaunay-cell orbits and an exact presentation of the corresponding closed
Delaunay cone. The cells and their decomposition are those of Delaunay
\cite{Delone}; the corresponding cone in the space of quadratic forms is a cell
of Voronoi's second reduction theory \cite{Voronoi1908,Voronoi1909}, studied in
this form in \cite{ErdahlRyshkov}, with \cite{Schuermann} as a modern
computational reference. As noted after \eqref{eq:quadratic-potential}, those
sources omit the factor $\frac12$; this rescaling leaves every cell and every
cone unchanged, so it is harmless here. This section describes how those facts are certified from
finite static data. The later sections use only the resulting cone
presentations and one selected cell from each list.

A static data file, \texttt{counterexample\_cells.py}, records 30 classical
and 58 fixed-theta full-dimensional lattice polytopes. It records the output
of the search, not the search procedure itself. The geometric checker
described in Section~\ref{sec:repro} imports no part of the project's search
code.

\subsection{Certifying and completing the cell lists}
\label{sec:cells}

Let $H$ be a positive-definite symmetric form, and let $D$ be a proposed
five-dimensional Delaunay cell. Choose six affinely independent vertices of
$D$, and solve for the affine function
\[
  h_D(x)=\ell_D\cdot x+d_D
\]
that agrees at those vertices with
\[
  q_H(x)=\frac12x^tHx.
\]
For every remaining listed vertex $v$, the equality
\[
  q_H(v)-h_D(v)=0
\]
is a linear condition on $H$. We call these the
\emph{co-sphericity equations} of $D$; a simplex contributes no additional
equation.

The checker first verifies the co-sphericity equations. Completing the
square then gives
\begin{equation}
\label{eq:completed-square}
  q_H(x)-h_D(x)
  =
  \frac{
    \bigl(x-H^{-1}\ell_D\bigr)^t
    H
    \bigl(x-H^{-1}\ell_D\bigr)
  }{2}
  -
  \left(
    d_D+\frac{\ell_D\cdot H^{-1}\ell_D}{2}
  \right).
\end{equation}
If the left-hand side is nonpositive, the Cauchy--Schwarz inequality bounds
each coordinate of $x-H^{-1}\ell_D$ by an explicit rational number involving
the corresponding diagonal entry of $H^{-1}$. The checker exhausts this
rigorously bounded integer box and verifies that the nonpositive locus
consists exactly of the listed vertices. These checks prove that every
polytope in the data is an exact Delaunay cell; no arbitrary search window
enters the proof.

The checker verifies that the cells are pairwise inequivalent under
lattice translation and computes their normalized volumes exactly. Volumes
are normalized so that a fundamental domain of $\Z^5$ has volume one.
Distinct Delaunay-cell orbits have disjoint interiors, so a total normalized
volume of one proves that the list is complete.

The classical list contains 30 cells, each with eight vertices and
normalized volume $1/30$. Thus the checker verifies
\[
  30\left(\frac1{30}\right)=1.
\]

The fixed-theta list contains 20 six-vertex cells of normalized
volume $1/120$, two six-vertex cells of normalized volume $1/60$, 32
seven-vertex cells of normalized volume $1/60$, and four nine-vertex cells
of normalized volume $1/15$. Thus the checker verifies
\[
  20\left(\frac1{120}\right)
  +2\left(\frac1{60}\right)
  +32\left(\frac1{60}\right)
  +4\left(\frac1{15}\right)
  =1.
\]

\subsection{Identifying the Delaunay cones}
\label{sec:rays}

For every displayed ray form $H$ and every listed cell $D$, the checker
proves the global inequality
\begin{equation}
\label{eq:global-empty-sphere}
  q_H(x)\geq h_D(x)
  \qquad
  \text{for every }x\in\Z^5.
\end{equation}
For a positive-definite ray, this follows from the bounded enumeration
derived from \eqref{eq:completed-square}.

Five classical rays are singular. Direct calculation gives
\[
  \operatorname{rank}(H_i)=4\quad(1\leq i\leq5),
  \qquad
  \operatorname{rank}(H_i)=5\quad(6\leq i\leq10).
\]
For each of the five singular rays, the checker first passes to the
quotient by the kernel of $H_i$, taken as a saturated sublattice of $\Z^5$.
Here \emph{saturated} means that the quotient lattice is torsion-free. For
each $1\leq i\leq5$, the certificate supplies a
kernel-plus-complement matrix of determinant $\pm1$, so the resulting change
of basis is unimodular. For every listed cell $D$, the checker also
verifies explicitly that the linear part $\ell_D$ of its affine interpolant
annihilates $\ker H_i$. Since $q_{H_i}$ is constant on cosets of
$\ker H_i$, this additional condition ensures that
$q_{H_i}-h_D$ descends to the quotient. Formula
\eqref{eq:completed-square} can then be applied to the induced
positive-definite form on that quotient.

Six of the eight fixed-theta rays have an even simpler certificate. For a
primitive linear form $w\in(\Z^5)^\vee$ and an integer $k$, they satisfy
\begin{equation}
\label{eq:rank-one-certificate}
  H=2ww^t,
  \qquad
  \{w\cdot v:v\in D\}=\{k,k+1\},
\end{equation}
and therefore
\[
  q_H(x)-h_D(x)
  =(w\cdot x-k)(w\cdot x-k-1)\geq0
  \qquad
  \text{for every }x\in\Z^5.
\]

Once verified, these inequalities show that the cone generated by the
displayed rays is contained in the closed Delaunay cone. For the reverse
containment, the checker first verifies that the co-sphericity equations
have the codimension of the displayed ray span: ten in the classical example
and seven in the fixed-theta example. It then exhibits a genuine
cell--lattice-point inequality for every facet of the ray cone,
producing ten facets in the classical case and eight in the fixed-theta case.

Finally, the checker verifies the ray structure directly. In a
$d$-dimensional span, an extreme ray is obtained by imposing $d-1$
independent active facet inequalities. The checker exhausts all
\[
  \binom{10}{4}=210
\]
choices in the five-dimensional classical span and all eight choices in the
eight-dimensional fixed-theta span, and it recovers exactly the
displayed rays. These checks establish that every form preserving the
listed subdivision lies in the displayed ray cone and hence prove equality
with the closed Delaunay cone, not merely containment in a refinement.

\subsection{Why the ordinary certificate suffices}
\label{sec:nomixed}

Once an ordinary Delaunay cone and a cell containing $0$ have been certified,
formula~\eqref{eq:slice-formula} identifies the required fibre-degree slice
of the actual mixed chart. Lemma~\ref{lem:overlap} uses only that slice, so
there is no need to construct or enumerate the full mixed cone.

\section{The classical counterexample}
\label{sec:classical}

We now construct the arithmetic part of the classical genus-five obstruction.
The identification of this arithmetic data with a mixed toric chart rests on
the geometric certificate described in Section~\ref{sec:certificate}, which
supplies a five-dimensional sharpened base cone and one fibre-degree slice.
Five active inequalities prove the minimality of each of two lattice points,
and a final equality shows that their positive translates meet.

\subsection{The form and its Delaunay cone}
\label{sec:classical-form}

Take $W=\Z^5$ and consider the symmetric form below. It arose in our
computer search, but the lattice is classical: $\Acl$ is four times a Gram
matrix of the dual root lattice $D_5^*$. What is new is the non-flat slice
over its Delaunay cone constructed below.
\[
  \Acl=
  \begin{pmatrix}
     4 & 0 & 0 & 0 & -2\\
     0 & 4 & 0 & 0 & -2\\
     0 & 0 & 4 & 0 & -2\\
     0 & 0 & 0 & 4 & -2\\
    -2 &-2 &-2 &-2 &  5
  \end{pmatrix}.
\]
Writing $x=(x_1,x_2,x_3,x_4,z)$, we have
\begin{equation}
\label{eq:classical-positive}
  2q_{\Acl}(x)
  =
  x^t\Acl x
  =
  \sum_{i=1}^{4}(2x_i-z)^2+z^2.
\end{equation}
Thus $\Acl$ is positive definite. Its determinant is $256$.

Use the upper-triangular coordinate order
\[
  (00,01,02,03,04,11,12,13,14,22,23,24,33,34,44)
\]
on the lattice of symmetric forms, and use the dual coordinate order on
$M_{\mathrm{cl}}=\Hom(N_{\mathrm{cl}},\Z)\cong\Z^{15}$. Define a surjection
\[
  \pi\colon M_{\mathrm{cl}}\longrightarrow\Z^5
\]
by
\begin{equation}
\label{eq:classical-quotient}
  \pi(m)
  =
  \bigl(
    -2m_{33}+m_{34},\,
    -2m_{22}+m_{24},\,
    -2m_{11}+m_{14},\,
    -2m_{00}+m_{04},\,
    m_{44}
  \bigr).
\end{equation}
Let
\[
  j\colon\Z^5\longrightarrow M_{\mathrm{cl}}
\]
place the five input coordinates, in order, in
$m_{34},m_{24},m_{14},m_{04},m_{44}$ and set all remaining coordinates to
zero. Then
\[
  \pi\circ j=\operatorname{id}_{\Z^5}.
\]

Let $C_{\mathrm{cl}}$ be the $10\times5$ matrix whose rows are
\[
  \begin{array}{ll}
    C_1=(-1,-1,-1,\phantom{-}0,2),
      &C_6=(-1,-1,-1,-1,3),\\
    C_2=(-1,-1,\phantom{-}0,-1,2),
      &C_7=(-2,-1,-1,-1,3),\\
    C_3=(-1,\phantom{-}0,-1,-1,2),
      &C_8=(-1,-2,-1,-1,3),\\
    C_4=(\phantom{-}0,-1,-1,-1,2),
      &C_9=(-1,-1,-2,-1,3),\\
    C_5=(-1,-1,-1,-1,2),
      &C_{10}=(-1,-1,-1,-2,3).
  \end{array}
\]
For $1\leq i\leq10$, let $H_i$ be the symmetric form whose coordinate row is
$C_i\pi$.

The geometric checker proves directly from the cell data that
$H_1,\dots,H_{10}$ are precisely the ten primitive rays of the closed
Delaunay cone $\sigma_{\mathrm{cl}}$. Their span has rank five,
$C_{\mathrm{cl}}$ has rank five, and
\begin{equation}
\label{eq:classical-interior}
  H_1+\cdots+H_{10}=5\Acl.
\end{equation}
This shows that $\Acl$ lies in the relative interior of
$\sigma_{\mathrm{cl}}$.

Since $\pi$ is surjective and the $H_i$ span the row space of $\pi$, its
kernel is the integral annihilator of the cone:
\[
  \ker\pi
  =
  \sigma_{\mathrm{cl}}^\perp\cap M_{\mathrm{cl}}
  =
  P_{\mathrm{cl}}^\times.
\]
Consequently, $\pi$ induces an isomorphism
\begin{equation}
\label{eq:classical-sharpening}
  M_{\mathrm{cl}}/
  \bigl(\sigma_{\mathrm{cl}}^\perp\cap M_{\mathrm{cl}}\bigr)
  \xrightarrow{\;\sim\;}
  \Z^5.
\end{equation}

One of the certified Delaunay cells, translated to contain the origin, is
\begin{equation}
\label{eq:classical-cell}
  \begin{aligned}
  \Dcl=\conv\bigl(
    &(-1,-1,-1,-1,-2),\ (-1,0,-1,-1,-2),\\
    &(-1,0,0,-1,-1),\quad (-1,0,0,0,-1),\\
    &(0,0,0,-1,-1),\qquad (0,0,0,0,-1),\\
    &(0,0,0,0,0),\qquad\quad (0,1,0,0,0)
  \bigr).
  \end{aligned}
\end{equation}
It contains the fibre degree
\[
  \ccl=(0,0,0,0,-1).
\]
Because $\ccl$ is a vertex of $\Dcl$, its Delaunay interpolant is evaluation
at that vertex. Direct evaluation on the ten rays gives
\[
  \bigl(
    \inner{u_{\Dcl}(\ccl)}{H_i}
  \bigr)_{i=1}^{10}
  =
  (1,1,1,1,1,3/2,3/2,3/2,3/2,3/2).
\]
After taking ceilings, define
\[
  b_{\mathrm{cl}}=(1,1,1,1,1,2,2,2,2,2).
\]

Under the quotient \eqref{eq:classical-sharpening}, the sharpened base
monoid and the image of the selected slice are
\begin{equation}
\label{eq:classical-slice}
  \Pcl
  =
  \{p\in\Z^5:C_{\mathrm{cl}}p\geq0\},
  \qquad
  \Scl
  =
  \{y\in\Z^5:C_{\mathrm{cl}}y\geq b_{\mathrm{cl}}\}.
\end{equation}
Since $C_{\mathrm{cl}}$ has rank five, $\Pcl$ is sharp.

The rational polyhedron defining $\Scl$ has recession cone
\[
  \{p\in\R^5:C_{\mathrm{cl}}p\geq0\},
\]
which is the real cone underlying $\Pcl$. The polyhedral form of Gordan's
lemma \cite{Gordan,CLS} therefore shows that $\Scl$ is finitely generated as a
$\Pcl$-set.
All geometric input to \eqref{eq:classical-slice} comes from the ordinary
certificate and the slice formula; no presentation of the full mixed cone is
used.

\subsection{Two minimal elements whose translates meet}
\label{sec:classical-obstruction}

The remaining proof is an integer calculation. Define
\[
  y_a=(0,0,-1,-1,0),
  \qquad
  y_b=(0,1,1,1,2).
\]
Their slack vectors are
\begin{equation}
\label{eq:classical-slacks}
  \begin{aligned}
    C_{\mathrm{cl}}y_a-b_{\mathrm{cl}}
      &=(0,0,1,1,1,0,0,0,1,1),\\
    C_{\mathrm{cl}}y_b-b_{\mathrm{cl}}
      &=(1,1,1,0,0,1,1,0,0,0).
  \end{aligned}
\end{equation}
Both are nonnegative, so $y_a,y_b\in\Scl$.

To prove that $y_a$ is minimal, suppose that $p\in\Pcl$ and
$y_a-p\in\Scl$. On each row where the first slack vector in
\eqref{eq:classical-slacks} vanishes, the inequalities for $p$ and $y_a-p$
give
\[
  C_ip\geq0
  \qquad\text{and}\qquad
  C_ip\leq0.
\]
Thus
\[
  C_1p=C_2p=C_6p=C_7p=C_8p=0.
\]
The matrix with rows $C_1,C_2,C_6,C_7,C_8$ has determinant $-1$, so
$p=0$. Hence $y_a$ is minimal.

The same argument applies to $y_b$. If $p\in\Pcl$ and
$y_b-p\in\Scl$, then
\[
  C_4p=C_5p=C_8p=C_9p=C_{10}p=0.
\]
The matrix with these five rows also has determinant $-1$, so again $p=0$.
Thus $y_b$ is minimal.

Now define
\[
  p_a=(0,0,1,1,1),
  \qquad
  p_b=(0,-1,-1,-1,-1).
\]
Their base-cone values are
\[
  \begin{aligned}
    C_{\mathrm{cl}}p_a&=(1,1,0,0,0,1,1,1,0,0),\\
    C_{\mathrm{cl}}p_b&=(0,0,0,1,1,0,0,1,1,1).
  \end{aligned}
\]
Thus $p_a$ and $p_b$ are nonzero elements of the sharp monoid $\Pcl$, hence
nonunits. Their translates meet:
\begin{equation}
\label{eq:classical-meeting}
  y_a+p_a=(0,0,0,0,1)=y_b+p_b.
\end{equation}

We must transfer this obstruction from the sharpened lattice back to the
original slice. Lift $y_a,y_b,p_a,p_b$ along the right inverse $j$ from
\eqref{eq:classical-quotient}. The inequalities in
\eqref{eq:classical-slice} show that $j$ carries $\Pcl$ into the original
base monoid $P_{\mathrm{cl}}$ and $\Scl$ into the original
$\ccl$-slice. It also preserves \eqref{eq:classical-meeting}.

If an element of $P_{\mathrm{cl}}$ could be subtracted from either lifted
minimal element, its image under $\pi$ would be zero by the minimality just
proved. Such an element lies in $\ker\pi=P_{\mathrm{cl}}^\times$ and is
therefore a unit. The two lifts are not unit translates because their images
under $\pi$ are distinct. More precisely, the right inverse gives
\[
  M_{\mathrm{cl}}
  =
  \ker\pi\oplus j(\Z^5),
\]
together with the decompositions
\[
  P_{\mathrm{cl}}
  =
  \ker\pi\oplus j(\Pcl),
  \qquad
  Q_{\ccl}
  =
  \ker\pi\oplus j(\Scl),
\]
where $\ker\pi$ is a group. These splittings also lift finite generation from
$\Scl$ to $Q_{\ccl}$.

With the geometric cone and cell identifications certified in
Section~\ref{sec:certificate}, all hypotheses of
Lemma~\ref{lem:overlap} now hold for the original fibre-degree summand. For
every field $k$, that summand is not flat over the base monoid algebra,
so the corresponding base change of the genus-five toric chart is not flat.
Since flatness is preserved by base change, the integral classical chart
cannot be flat either. Hence the classical mixed Delaunay--Voronoi morphism
over $\Z$ is not flat in genus five.

The ancillary script
\texttt{verify\_classical\_certificate.py}
independently checks the arithmetic from \eqref{eq:classical-quotient}
through \eqref{eq:classical-meeting}, using only integer arithmetic.

\section{The fixed-theta counterexample}
\label{sec:theta}

The fixed-theta example uses the same algebraic obstruction but a different
lattice and a different minimality argument. A non-unimodular Delaunay
simplex produces a lattice degree not generated by its vertices. A parity relation among four rays then forces two
elements in that degree to be minimal modulo units.

\subsection{The \texorpdfstring{$\rho=0$}{rho=0} lattice}
\label{sec:theta-lattice}

The local tropical charts of $\Nc_g$ are indexed by a theta characteristic
\[
  \rho\in W/2W.
\]
This use of ``characteristic'' refers to the theta-characteristic label and
not to the residue characteristic of the ground field. For the genus-five
counterexample, we work only on the chart $\rho=0$.

Let $\SymBil(W,\Z)$ denote the group of integral symmetric bilinear forms on
$W$, and let $\diag(B)$ be the vector of diagonal entries of $B$. The
$\rho=0$ fixed-theta lattice is
\begin{equation}
\label{eq:theta-lattice}
  L_0
  =
  \left\{
    B\in\SymBil(W,\Z):
    \diag(B)\text{ is coordinatewise even}
  \right\}.
\end{equation}
It is identified with $Q_0(W)$ by sending $B$ to the integral quadratic
function
\[
  a_B(x)=\frac12B(x,x).
\]
In the notation of Faltings--Chai \cite[Chapter~IV, Section~7,
pp.~132--133]{FaltingsChai}, $L_0$ is the image of $Q_0(X)$ in $B(X)$, which
they record has index $2^g$ in $B(X)$; here $2^5=32$ is the determinant of
\eqref{eq:theta-basis}.

In the symmetric coordinate order
\[
  (00,01,02,03,04,11,12,13,14,22,23,24,33,34,44),
\]
the columns of
\begin{equation}
\label{eq:theta-basis}
  K_0=
  \diag(2,1,1,1,1,2,1,1,1,2,1,1,2,1,2)
\end{equation}
form a $\Z$-basis of $L_0$. Thus $z\in\Z^{15}$ is the intrinsic coordinate
vector of the form whose ambient coordinate vector is $K_0z$.

Let
\[
  M_\theta=\Hom(L_0,\Z).
\]
The basis \eqref{eq:theta-basis} and its dual identify both $L_0$ and
$M_\theta$ with copies of $\Z^{15}$. We distinguish them by role: ray vectors
lie in the primal copy, slice variables lie in the dual copy, and their
pairing is the standard dot product.

\subsection{A Delaunay simplex and a missing degree}
\label{sec:theta-form}

Take $W=\Z^5$ and consider the following form, which we found by computer
search; we know of no earlier appearance of it:
\[
  B_\theta=
  \begin{pmatrix}
    14 &  9 &  7 &  7 & 14\\
     9 & 16 &  7 &  7 & 14\\
     7 &  7 & 16 &  7 & 14\\
     7 &  7 &  7 & 16 & 14\\
    14 & 14 & 14 & 14 & 24
  \end{pmatrix}.
\]
Its leading principal minors are
\[
  14,\qquad 143,\qquad 1700,\qquad 19017,\qquad 57744.
\]
They are positive, so Sylvester's criterion shows that $B_\theta$ is
positive definite. Its diagonal entries are even, and therefore
$B_\theta\in L_0$.

The geometric certificate lists 58 full-dimensional
Delaunay-cell orbits: 22 have six vertices, 32 have seven vertices, and four
have nine vertices. The checker verifies that their exact normalized
volumes sum to one.

The checker also verifies that the co-sphericity equations have rank
seven and that eight explicit cell--lattice-point inequalities witness all
eight facets of the ray cone displayed in
Section~\ref{sec:theta-slice}. These checks establish that this
eight-dimensional cone is exactly the closed Delaunay cone. The checker
further verifies that it contains $B_\theta$ in its relative interior and
contains the full-dimensional Delaunay simplex
\begin{equation}
\label{eq:theta-simplex}
  D_\theta=\conv(0,e_1,e_2,e_3,e_4,v),
  \qquad
  v=(1,1,1,1,-2),
\end{equation}
where $e_1,\dots,e_4$ are the first four standard basis vectors.

The determinant of the five nonzero vertex columns is $-2$. The lattice
point
\begin{equation}
\label{eq:theta-missing-degree}
  c_\theta=(1,1,1,1,-1)
  =
  \frac{e_1+e_2+e_3+e_4+v}{2}
\end{equation}
therefore lies in $\Cone(D_\theta)$. The five nonzero vertices are linearly
independent, so the coefficients in
\eqref{eq:theta-missing-degree} are unique. Since those coefficients are not
integers, $c_\theta$ does not lie in the semigroup generated by the vertices
of $D_\theta$.

This is the known phenomenon of Delaunay cells that fail to be generating in
the sense of \cite[Definition~1.13]{AlexeevNakamura}. Such cells do not occur
for $g\leq4$ and first occur in dimension five. Erdahl and Ryshkov state,
without an explicit example, that in dimension five there are exactly two
types of Delaunay simplex: the edge vectors of the first generate the
lattice, and those of the second generate a sublattice of index two
\cite[p.~796]{ErdahlRyshkov}; \cite[1.14]{AlexeevNakamura} cites this for the existence of
non-generating cells in dimension five, and
\cite[Remark~1.17]{AlexeevNakamura} records that such cells are responsible
for the combinatorial complications of genus five. The simplex $D_\theta$ is
therefore of the second type. What is ours is the form $B_\theta$ realizing
it in the even-diagonal lattice $L_0$, and the parity obstruction of
Section~\ref{sec:theta-obstruction} that it supports.

\subsection{The eight-ray slice}
\label{sec:theta-slice}

The primitive rays of the closed Delaunay cone, expressed in the
intrinsic primal coordinates of \eqref{eq:theta-basis}, are
\begin{equation}
\label{eq:theta-rays}
  \begin{aligned}
    r_0&=(0,0,0,0,0,0,0,0,0,0,0,0,1,0,0),\\
    r_1&=(0,0,0,0,0,0,0,0,0,1,0,0,0,0,0),\\
    r_2&=(0,0,0,0,0,0,0,0,0,1,2,2,1,2,1),\\
    r_3&=(0,0,0,0,0,1,0,0,0,0,0,0,0,0,0),\\
    r_4&=(1,1,1,1,2,1,1,1,2,1,1,2,1,2,2),\\
    r_5&=(1,2,0,2,2,1,0,2,2,0,0,0,1,2,1),\\
    r_6&=(1,2,2,0,2,1,2,0,2,1,0,2,0,0,1),\\
    r_7&=(4,4,4,4,8,4,4,4,8,4,4,8,4,8,7).
  \end{aligned}
\end{equation}
They have rank eight and satisfy
\begin{equation}
\label{eq:theta-interior}
  K_0(r_0+\cdots+r_7)=\vect(B_\theta).
\end{equation}
This positive decomposition shows directly that $B_\theta$ lies in the
relative interior.

Equation~\eqref{eq:theta-missing-degree} determines the Delaunay interpolant:
\begin{equation}
\label{eq:theta-interpolant}
  \begin{aligned}
    u_{D_\theta}(c_\theta)
      &=
      \frac{
        \epsilon_{e_1}+\epsilon_{e_2}+\epsilon_{e_3}
        +\epsilon_{e_4}+\epsilon_v
      }{2}\\
      &=
      (1,1/2,1/2,1/2,-1,1,1/2,1/2,-1,\\
      &\hspace{5.1em}1,1/2,-1,1,-1,2)
      \in (M_\theta)_\Q.
  \end{aligned}
\end{equation}
Pairing this vector with the rays in \eqref{eq:theta-rays} gives the
integral lower-bound vector
\begin{equation}
\label{eq:theta-bounds}
  b_\theta=(1,1,1,1,3,2,2,10).
\end{equation}

Let $R_\theta$ be the $8\times15$ matrix whose rows are
$r_0,\dots,r_7$. For $m\in M_\theta\cong\Z^{15}$, the entries of
$R_\theta m$ are the pairings $\inner{m}{r_i}$. The base monoid and the
selected slice are therefore
\begin{equation}
\label{eq:theta-slice}
  P_\theta
  =
  \{p\in\Z^{15}:R_\theta p\geq0\},
  \qquad
  S_\theta
  =
  \{m\in\Z^{15}:R_\theta m\geq b_\theta\}.
\end{equation}
The unit group is
\[
  P_\theta^\times=\ker(R_\theta)\cap\Z^{15}.
\]

The polyhedron defining $S_\theta$ has recession cone
\[
  \{p\in\R^{15}:R_\theta p\geq0\},
\]
the real cone underlying $P_\theta$. Gordan's lemma \cite{Gordan,CLS}
therefore shows that $S_\theta$ is finitely generated as a $P_\theta$-set.

\subsection{The parity obstruction}
\label{sec:theta-obstruction}

We now exhibit two points whose slack is concentrated in different
coordinates. A parity relation among four rays prevents either slack from
being reduced by a nonunit.

Define
\[
  \begin{aligned}
    f_a&=(-4,1,0,0,0,1,0,0,0,1,-1,0,1,0,2),\\
    f_b&=(-1,0,0,0,0,1,0,0,0,1,-1,0,1,0,1).
  \end{aligned}
\]
Direct multiplication gives
\begin{equation}
\label{eq:theta-slacks}
  \begin{aligned}
    R_\theta f_a-b_\theta&=(0,0,1,0,0,0,0,0),\\
    R_\theta f_b-b_\theta&=(0,0,0,0,0,0,0,1).
  \end{aligned}
\end{equation}
Thus $f_a,f_b\in S_\theta$. Together, the two slack vectors also show that
each coordinate of $b_\theta$ is attained as a minimum on $S_\theta$.

The required parity relation is
\begin{equation}
\label{eq:theta-parity-rays}
  \begin{aligned}
    r_0+r_1+r_2+r_7
      &=(4,4,4,4,8,4,4,4,8,6,6,10,6,10,8)\\
      &=2(2,2,2,2,4,2,2,2,4,3,3,5,3,5,4),
  \end{aligned}
\end{equation}
whereas the corresponding lower bounds have odd sum:
\begin{equation}
\label{eq:theta-parity-bounds}
  (b_\theta)_0+(b_\theta)_1+(b_\theta)_2+(b_\theta)_7
  =1+1+1+10
  =13.
\end{equation}
Consequently, no integral point can attain all eight lower bounds
simultaneously: pairing with the even vector in
\eqref{eq:theta-parity-rays} gives an even integer, while equality in the
four indicated coordinates would give the odd integer in
\eqref{eq:theta-parity-bounds}.

Suppose that $p\in P_\theta$ and $f_a-p\in S_\theta$. From
\eqref{eq:theta-slacks},
\[
  0\leq R_\theta p\leq(0,0,1,0,0,0,0,0)
\]
componentwise. Pairing $p$ with \eqref{eq:theta-parity-rays} shows that
\[
  (R_\theta p)_0+(R_\theta p)_1
  +(R_\theta p)_2+(R_\theta p)_7
\]
is even. Only $(R_\theta p)_2$ can be nonzero, and it lies between zero and
one. Hence $(R_\theta p)_2=0$, so $R_\theta p=0$. Thus $p$ is a unit, and
$f_a$ is minimal modulo units.

For $f_b$, the same argument leaves only $(R_\theta p)_7$ potentially
nonzero. Parity forces this coordinate to be even, while
\eqref{eq:theta-slacks} bounds it between zero and one. Therefore
$R_\theta p=0$, and $f_b$ is also minimal modulo units.

The two elements are not unit translates because
\[
  R_\theta f_a\neq R_\theta f_b.
\]
Indeed, unit translates have the same image under $R_\theta$.

To make their positive translates meet, define
\[
  \begin{aligned}
    p_a&=(4,-1,0,0,0,0,0,0,0,0,1,0,0,0,-2),\\
    p_b&=(1,0,0,0,0,0,0,0,0,0,1,0,0,0,-1).
  \end{aligned}
\]
Their ray values are
\[
  R_\theta p_a=(0,0,0,0,0,0,0,2),
  \qquad
  R_\theta p_b=(0,0,1,0,0,0,0,1).
\]
Both are nonzero and nonnegative, so $p_a,p_b\in P_\theta$ are nonunits.
Finally,
\begin{equation}
\label{eq:theta-meeting}
  f_a+p_a=f_b+p_b
  =(0,0,0,0,0,1,0,0,0,1,0,0,1,0,0).
\end{equation}

Within the slice, we have found two elements that are minimal
modulo units, are inequivalent modulo units, and have coinciding translates
by nonunits. With the geometric cone and cell identifications certified
in Section~\ref{sec:certificate}, the finite-generation statement following
\eqref{eq:theta-slice} and Lemma~\ref{lem:overlap} prove that, for every
field $k$, this fibre-degree summand is not flat. Hence the corresponding
base change of the fixed-theta genus-five chart is not flat. Since flatness
is preserved by base change, the integral fixed-theta chart, and therefore
the fixed-theta mixed Delaunay--Voronoi morphism over $\Z$, is non-flat in
genus five.

The ancillary script
\texttt{verify\_theta\_certificate.py}
independently checks the arithmetic from Section~\ref{sec:theta-form}
through \eqref{eq:theta-meeting}, using only integer and rational
arithmetic.

\section{Consequences in other genera}
\label{sec:genera}

We now show that the genus-five examples propagate to higher genus, and we
prove that the fixed-theta model is flat in genera at most four.

The genus-$g$ cone stack for $\Nc_g$ contains the charts attached to every
free lattice of rank at most $g$
\cite[Definition~4.14 and Proposition~6.18]{BBHdJ}. Consequently, the
rank-five fixed-theta chart constructed above occurs on the boundary in every
genus $g\geq5$. If the global morphism were flat, its base change to this
chart would be flat, contradicting the conclusion of
Section~\ref{sec:theta}. The fixed-theta morphism is therefore non-flat for
every $g\geq5$.

For $g\leq4$, Nakamura--Sugawara \cite[Theorem~1.3]{NakamuraSugawara} prove
that every Delaunay decomposition is simplicially generating; they attribute
the statement to Voronoi \cite{Voronoi1909}, where they record it as only
implicit, and \cite[1.14]{AlexeevNakamura} attributes the corresponding total
generation to Voronoi as well. In the form used here,
the cone on each Delaunay cell is covered by generating subcones such that
every lattice degree in one of those subcones is a nonnegative integral sum
of lattice points of the cell; these lattice points are its vertices.

It remains to check that this result applies on every theta-characteristic
chart. Let $\rho\in W/2W$, and choose a representative in $W$, also denoted
$\rho$.
Let $Q_\rho(W)$ be the corresponding lattice of integer-valued
quadratic functions $a$ on $W$ satisfying $a(\rho-w)=a(w)$ and $a(0)=0$.
Modulo constants, this is the lattice $Q_\rho(X)$ of Faltings--Chai
\cite[Chapter~IV, Section~7, pp.~132--133]{FaltingsChai}; we use it in the
form of \cite[Section~4.3.2]{BBHdJ}. If
$a\in Q_\rho(W)$ has associated symmetric bilinear form $B$, then
\begin{equation}
\label{eq:rho-potential}
  a(w)
  =
  \frac12\bigl(B(w,w)-B(\rho,w)\bigr).
\end{equation}
Thus $a$ differs from the ordinary quadratic form
$w\mapsto\frac12B(w,w)$ by a linear function. Since the linear term $\ell$
in \eqref{eq:general-mixed-cone} varies freely, this difference is absorbed
into $\ell$. The resulting cells are therefore the ordinary Delaunay cells
to which the theorem of Nakamura--Sugawara applies.

Moreover, the definition of $Q_\rho(W)$ gives
\[
  \epsilon_v(a)=a(v)\in\Z
  \qquad
  \text{for every }v\in W.
\]
Although \eqref{eq:rho-potential} contains a factor of $1/2$, its value is
integral by the defining condition on $Q_\rho(W)$. This construction is over
$\Z$ and does not invert $2$, so the same lattice and monoid calculation
applies after base change to residue characteristic two.

Now fix any degree $c\in W$. The cones on the full-dimensional Delaunay
cells in the star of $0$ cover $W_\R$. Hence there is a full-dimensional
cell $D$ containing $0$ such that $c\in\Cone(D)$. By simplicial generation,
$c$ belongs to a generating subcone and therefore admits an expression
\[
  c=\sum_v n_vv
  \qquad
  \text{with }n_v\in\Z_{\geq0},
\]
where $v$ ranges over vertices of $D$. Consequently,
\[
  u_D(c)=\sum_v n_v\epsilon_v
  \pmod{\sigma^\perp}
\]
has an integral representative, say $m_c\in M$. Formula
\eqref{eq:slice-formula} then gives
\[
  Q_c=m_c+P
\]
and therefore
\[
  \Z[Q_c]=X^{m_c}\Z[P]\cong\Z[P]
\]
as $\Z[P]$-modules. Since this holds for every $c\in W$, the integral
degree decomposition
\[
  \Z[Q]=\bigoplus_{c\in W}\Z[Q_c]
\]
expresses $\Z[Q]$ as a free, and hence flat, $\Z[P]$-module.

It remains to pass from the zero-cell charts to all mixed cones. Every
Delaunay cell can first be translated so that one of its vertices is $0$,
and the mixed fan is invariant under these lattice translations. A mixed
cone attached to a nonzero-dimensional cell is then a face of the
corresponding zero-cell cone; on affine toric charts, passage to such a face
is localization \cite{KKMS,CLS}. These translation and face compatibilities are part of the
mixed-fan construction
\cite[Definition~4.28 and Definition~6.16]{BBHdJ}. Thus all mixed toric
charts are flat over $\Z$.

Finally, the standard toroidal chart construction of
\cite{NamikawaLNM,AMRT} and \cite[Chapter~IV, Section~7, and Chapter~VI,
Section~1]{FaltingsChai}, in the form of
\cite[Sections~2.5, 4.3.2, 4.3.4, and~6.2]{BBHdJ}, supplies strict flat
covers by these local toric models. Flatness is fpqc-local on both source and
target \cite[Tags~02L2 and~036K]{Stacks}, so it descends from the toric charts
to the morphism of algebraic stacks. This proves that the fixed-theta mixed
Delaunay--Voronoi morphism is flat over $\Z$ for $g\leq4$, including in
residue characteristic two.

Combining this with the genus-five obstruction gives the sharp threshold
\begin{equation}
\label{eq:fixed-theta-threshold}
  \text{the fixed-theta mixed Delaunay--Voronoi morphism is flat}
  \quad\Longleftrightarrow\quad
  g\leq4.
\end{equation}

The classical rank-five chart likewise occurs on the boundary in every genus
$g\geq5$, so the classical morphism is non-flat in all those genera. The low-genus fixed-theta proof does not settle
the corresponding classical question: the classical model uses
$N_{\mathrm{cl}}=\SymBil(W,\Z)$, whereas the fixed-theta model on the
$\rho=0$ chart uses the even-diagonal sublattice $L_0$ from
\eqref{eq:theta-lattice}; see
\cite[Sections~4.3.1--4.3.4 and~6.2]{BBHdJ} for the two integral chart
constructions.

\section{Reproduction and trust boundary}
\label{sec:repro}

The certificate consists of four ancillary files accompanying this note: the
static data file \texttt{counterexample\_cells.py} and the three checking
scripts named below. The computational material is divided according to its
mathematical role.

The two arithmetic checkers verify the displayed lattice calculations and
require only Python~3, with no further dependencies:
\begin{verbatim}
python3 verify_classical_certificate.py
python3 verify_theta_certificate.py
\end{verbatim}

The geometric certificate requires SageMath. It is run from the directory
containing the ancillary files:
\begin{verbatim}
sage -python verify_geometric_link.py both
\end{verbatim}
It imports no search code; its only input is the explicit data in
\texttt{counterexample\_cells.py}. With SageMath~10.7 it runs in about ten
seconds. Each script prints its checks and stops with an error if any
assertion fails.

The SHA-256 checksums of the four files are:
{\footnotesize
\begin{verbatim}
counterexample_cells.py
  f44b5c36133f66b798fdf76529097a39bd0c56da2b158adae9346d3f8ecf80e9
verify_classical_certificate.py
  186a78c952c23be654ada9f0c290f5a0de41271286404465092f65405f6f768c
verify_geometric_link.py
  4f9854d8c1304563ed0dc025d76f6360c286cdf07ac56e44ae8a42cd0e3c408e
verify_theta_certificate.py
  4e880b9d8ad0c86a0132f43b25d8540d2c750db3f5433412e7c44c2fe51dee5d
\end{verbatim}
}

The scripts certify the finite geometric presentations and the subsequent
integer and rational arithmetic: the completeness of the 30- and 58-cell
lists, the global empty-sphere inequalities, the facet witnesses, and the
equality of the displayed ray cones with the closed Delaunay cones. That is
the machine-checked part of the argument, and it is the whole of it.
Everything outside that boundary is ordinary mathematics, to be checked by
reading: the standard toroidal-chart description of the mixed
Delaunay--Voronoi models, the polyhedral duality behind the slice
formula~\eqref{eq:slice-formula}, the moduli-theoretic identification of the
$\Nc_g$ cover, the local-algebra argument of Lemma~\ref{lem:overlap}, and
the theorem of Nakamura--Sugawara.

\section*{Acknowledgements}

Part of this work has been carried out at the Institute for Computer-Aided
Reasoning in Mathematics (ICARM), which is supported by NSF Grant DMS 2425401. David Holmes is very grateful to the organisers and other participants of the Workshop on Algebraic Geometry and Machine Learning for an enjoyable and informative week.

\end{document}